\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A uniform gap for angular vehicle routing},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 90B06, 60D05, 68W25, 90C27},
  pdfkeywords={capacitated vehicle routing, sweep heuristic, geometric probability, approximation algorithms}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{tailSize}{3}{%
  \textbf{[MISSING VAL: #1]}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{tailSize}{three}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[A uniform gap for angular vehicle routing]{A uniform gap for angular vehicle routing}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\subjclass[2020]{90B06, 60D05, 68W25, 90C27}
\keywords{capacitated vehicle routing, sweep heuristic, geometric probability, approximation algorithms}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/uniform-counterexample-nie-zhou-angular-partition}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We disprove Conjecture 2 of Nie and Zhou on angular blocks in unit-demand Euclidean vehicle routing. There are constants $\gamma,\rho>0$, a finite set $\Lambda$ of positive scales and a threshold $k_0$. For each fixed depot at distance at most $\rho$ from the closed unit square, one can choose $L_k\in\Lambda$ for $k\ge k_0$ before choosing the block sizes or drawing the sample. Take $\lfloor L_k^2 k^2\rfloor$ independent uniform customers in the square and vehicle capacity $k$. For every sequence of positive integers $M_k=o(k)$, split the angular order into consecutive blocks of $M_k k$ customers, retaining the remainder. With probability tending to one, every list of feasible plans, one per block, costs at least $(1+\gamma)$ times the unrestricted optimum. This includes solving all blocks exactly. The constants are nonexplicit. Companion page and archive: \url{https://mathdiscoveries.org/results/uniform-counterexample-nie-zhou-angular-partition}.
\end{abstract}

\maketitle

\section{The cost of committing to an order}

When customers are grouped by angle, a vehicle visiting a distant
customer may be forbidden to collect a nearer one along its way.
We detect the cost of that restriction by comparing several angular
partitions at once.

Nie and Zhou~\cite{NZ,ESA} use the following rule. For a fixed depot
$O\in\mathbb R^2$, sort the labelled customers by polar angle in
$[0,2\pi)$ about $O$. We give the depot angle zero and break ties by
label, which matters with probability zero. For positive integers $k,M$ the block with index $i$, starting at
one, consists of ranks
\[
 (i-1)Mk < j\le \min(iMk,n).
\]
Use $\lceil n/(Mk)\rceil$ blocks. Each route starts and ends at $O$,
visits at most $k$ customers and has Euclidean polygonal length. A
plan serves every occurrence exactly once. Write $C_O(A)$ for the least
total length for the multiset $A$, suppressing $k$, and put
\[
 S_M(V)=\sum_i C_O(V_i),\qquad
 \mathrm{OPT}=C_O(V).
\]
Here $V_i$ is the multiset in block $i$. Repeated visits in a covering
walk can be shortcut. Algorithm 1 permits a factor $1+1/M$ within each
block. Its cost is at least $S_M$ regardless of running time.

For independent uniform points of $Q=[0,1]^2$, their Theorem~1
gives an asymptotically almost sure upper bound of $1.55$ for sufficiently
large fixed $M$. Conjecture~2 of the preprint~\cite{NZ} states that for
each $\varepsilon>0$ some constant $M$ gives a factor $1+\varepsilon$
for arbitrary capacities. The conference version~\cite{ESA} repeats it
as Conjecture~8. We disprove it.
Mathieu and Zhou~\cite[Theorem~1]{MZ,ISAAC} obtained a positive loss at
$k=\sqrt n$ for iterated tour partitioning with a suitably chosen
approximate travelling salesman tour and a particular depot. No input
tour can be chosen in the present problem.

Other algorithms do reach a factor $1+\varepsilon$. Friggstad et
al.~\cite[Theorem~1]{PTAS} give a polynomial-time approximation scheme
for every planar instance with unit demands. Das and
Mathieu~\cite[Theorem~1.1]{DM} had given a quasi-polynomial one.
Neither scheme groups the customers by angle, so our result limits
the angular rule and leaves these schemes untouched.

\begin{theorem}[Feasible outputs]\label{thm:all}
There are $\gamma,\rho>0$, a finite $\Lambda\subset(0,\infty)$ and
an integer $k_0$ such that for every fixed $O$ with
$\operatorname{dist}(O,Q)\le\rho$ one can choose a deterministic
sequence $L_k\in\Lambda$ for $k\ge k_0$ with the following property.
Set $n_k=\lfloor L_k^2 k^2\rfloor$. For every positive integer
sequence $M_k$ with $M_k/k\to0$, sample $n_k$ independent uniform
points in $Q$. With probability tending to one, every list of feasible
plans, one per angular block, has total length at least
$(1+\gamma)\mathrm{OPT}$.
\end{theorem}

For each sample this event equals
$S_{M_k}(V)\ge (1+\gamma)\mathrm{OPT}$. Indeed, each nonempty
block admits finitely many orders and route cuts, including the
plan of singleton routes. We can therefore take a minimizing plan
on every block simultaneously. Conversely, each feasible list costs
at least the sum of these minima.

\begin{corollary}[Failure of the conjecture]\label{cor:failure}
For some $\rho>0$, Conjecture~2 of Nie and Zhou fails at every depot
within distance $\rho$ of $Q$, including depots outside $Q$.
\end{corollary}

The loss, radius, threshold and menu of scales are uniform. The choice
from the menu may vary with depot and capacity. Convergence is for
each prescribed sequence of block parameters.

\section{A deterministic comparison}

First, we bound the cost of repairing blocks cut by a fixed partition.
Second, we prove that at least one partition in a finite list incurs
a loss on the scale of the capacity. We then transfer this loss from
a triangle to the square and to nearby depots. Deleting customers by shortcutting never increases
cost. Combining plans shows subadditivity. In a bounded region with
bounded depot distance a constant $K$ gives
\begin{equation}\label{eq:growth}
 C_O(A)\le K(\sqrt m+m/k+1),\quad m=|A|.
\end{equation}
Indeed, divide an enclosing square into about $\sqrt m$ vertical
strips and visit each strip in monotone vertical order, alternating
directions. Vertical travel and transitions cost $O(\sqrt m+1)$
and the horizontal excursions within strips cost $O(\sqrt m)$.
Cut this walk every $k$ visits and connect the ends to the depot.
Also, two routes whose combined load fits can be joined by shortcutting
the intermediate depot. After merging, at most one route is at most
half full, so moving the depot through distance $d$ costs at most
$2d(2m/k+1)$ in either direction.

Partition the circle into a fixed finite collection of sectors.
Only a bounded number of blocks can straddle cuts. For example, let
$k=4$, $M=2$ and $n=19$. A cut after rank $11$ splits only the block
of ranks $9$ through $16$. The last block has $\val{tailSize}$ customers
since $19-2\cdot 8=3$.
This illustrates the accounting and gives no estimate of the loss.
Keep the plans of intact blocks. Route the customers of each crossing
block separately on each side of each cut by~\eqref{eq:growth}.
Thus, for sector multisets $A_i$,
\begin{equation}\label{eq:cut}
 \sum_i C_O(A_i)\le S_M+B(\sqrt{Mk}+M+1).
\end{equation}
The constant $B$ can be fixed for a finite list of partitions. The
error divided by $k$ tends to zero precisely in the range we use.

\section{The finite fan estimate}\label{sec:fan}

Use depot zero and draw $16k^2$ independent uniform points in
$[-2,2]^2$. Write $E_k(A)$ for the expected optimum of those falling
in $A$. For $0<H\le1$ let
\[
 T_H=\{(x,y):0<x<H,\ x/4<y\le x/2\}.
\]
A fan cuts this triangle by finitely many slopes from $1/4$ to $1/2$.
Its parts are denoted by $P_i$. The essential geometric input is the
following estimate.

\noindent\textbf{Finite fan estimate.}
There exist a finite list of fans and $\eta>0$ such that for every
sufficiently large $k$ some member satisfies
\begin{equation}\label{eq:gap}
 \sum_i E_k(P_i)-E_k(T_H)\ge\eta k .
\end{equation}

\begin{proof}
All regions below use the same sample. Only their marginal laws
enter the expectations.

\medskip
\noindent\textbf{Tour lengths and cell costs.}
Mathieu and Zhou~\cite[Lemma~5]{MZ} use the almost sure tour limit
of Beardwood, Halton and Hammersley~\cite{BHH}. We prove the mean
version needed here directly. Let $f(n)$ be the expected shortest
closed tour through $n$ uniform points of a unit square, with no
depot. The strip construction gives $f(n)=O(\sqrt n+1)$.
Adding $l$ points costs at most $O(\sqrt l+1)$ by joining tours.
Deletion is free, so the same bound controls changes in either
direction under a coupling by initial segments.

Fix $a$ and tile the square into $p^2$ cells with
$p=\lfloor\sqrt{n/a}\rfloor$. The count $N$ in each cell has mean
tending to $a$ and variance at most its mean. Conditional on $N$,
the local points are uniform. Join cell tours by a snake through
cell centres, paying $O(p)$ for the snake and all detours to the
tours. Scaling each tour by $1/p$ gives
\[
 f(n)\le p\,\mathbb E f(N)+O(p).
\]
Since $\mathbb E\sqrt{|N-a|}\le
(\mathbb E(N-a)^2)^{1/4}$, the upper limit of $f(n)/\sqrt n$ is
at most $f(a)/\sqrt a+O(a^{-1/4})$. Take $a$ through a sequence
attaining the lower limit. Denote the resulting limit by $\beta$.
A point has no neighbour within $1/(4\sqrt n)$ with probability
at least $1-\pi/16$ by a union bound. Sum the outgoing edge bounds
to get $\beta\ge(1-\pi/16)/4>1/5$.

In our sample of intensity $k^2$, a square of side $l$ has count
of mean $l^2 k^2$ and standard deviation at most $lk$.
The same coupling and scaling give mean tour length
$\beta l^2 k+o(k)$. For any fixed polygonal region $A$, cover it
by a finite square grid from outside. Joining these tours costs
only a bounded extra length for fixed grid. Let the mesh tend to
zero after $k$ tends to infinity. This proves the upper limit
$\beta |A|$ after division by $k$. Applying it to the complement
and joining the two tours gives the matching lower limit from
the ambient square. All regions used for this estimate have
boundary of area zero, so the same grid argument applies.

Shortcutting the depot gives a tour lower bound. For the reverse
estimate, cut the tour in each grid cell into runs of at most $k$,
paying at most twice the largest depot distance in the cell per
run. The extra run per cell has bounded total cost for a fixed grid.
The expected count divided by $k^2$ is the area. Taking the mesh
limit in these upper sums gives
\[
 \beta|A|-o(1)\le E_k(A)/k
 \le\int_A(\beta+2|z|)\,dz+o(1).
\]
\medskip
\noindent\textbf{A strict upper estimate.}
For $W(R,u)=\{0<x<R,\ |y|<ux/R^2\}$ the area is $u$ and the mean
abscissa is $2R/3$. The upper estimate per unit area tends to
$\beta+4R/3$ as the wedge narrows. For $1/2\le R\le1$,
all sufficiently small fixed $u>0$ and then large $k$,
\[
 E_k(W(R,u))/(ku)\le\beta+4R/3-\delta
\]
with a common $\delta>0$.
We adapt the mixed tours of Mathieu and Zhou~\cite[Section~3.1]{MZ}.
They visit nearby strips on the way to and from a distant rectangle.
Here we visit one near group on the outward trip and split a single
far tour among the vehicles. Put $\nu=u/10^6$.
Use near abscissae from $1/4$ to $3/10$, with heights from zero to
$\omega=u/(2\cdot10^7)$, and far abscissae from $3/10$ to
$3/10+10^{-5}$, with heights from zero to $W=0.099749u$.
These disjoint rectangles, taken half open, have areas $\nu/400$
and $q\nu$ with $q=0.99749$. Allocate
$g=\lceil k/400\rceil$ near places per vehicle and $k-g$ far
places. For large $k$ the latter is at least $qk$. The larger of
the two required route counts has expectation at most
$\nu k+O(1)$ by the binomial standard deviation bound.

Group near points in height order and visit each group by increasing
abscissa. The sum of their height spans is at most $\omega$.
Cut a far tour consecutively. Beyond its length, each combined
route costs at most twice the far endpoint abscissa plus $3W$ and
$g$ times its near height span. In units of $\nu k$ the old integral
on the rectangles minus this new upper bound is at least
\begin{align*}
 &(\beta+1/2)/400+3q/5\\
 &\quad-2(3/10+10^{-5})-3W\\
 &\quad-(1/400+10^{-5})\omega/\nu-o(1).
\end{align*}
The far tour term $\beta q$ cancels. Substituting $\beta\ge1/5$
gives a positive margin for small $u$. The error in replacing
$|z|$ by $x$ in the wedge integral is $O(u^2)$, absorbed by that
margin times $\nu$. This proves the claimed strict saving.

\medskip
\noindent\textbf{One comparison across several radii.}
Let $t>0$ be small and $b$ a large integer, unrelated to the block
parameter. Write
\[
 \lambda=(1+t)^{1/b},\quad H_h=\lambda^{-h},
 \quad R_j=\sqrt{5/4}\,\lambda^{-j}.
\]
Use the profile $a_j=E_k(W(R_{j+2},u))/(ku)$.
The two-index offset lets us inscribe the rotated wedges in the triangles.
The map $(x,y)\mapsto(x/(1+t),(1+t)y)$ takes one wedge exactly
to the wedge at index $j+b$, preserving area.

Here is the sign estimate used in the comparison. Take a smooth weight $w$ rising
from zero to one between $\varepsilon/2$ and $\varepsilon$, staying one up
to $3/5$, then decreasing smoothly to zero by $9/10$. Define
\[
 \Theta(R)=\int_R^1 w(s)s^{-3}\,ds,
\]
\[
 B=R^3\Theta(R)-Rw(R),\quad B_+=\max(B,2B).
\]
Here $B_+$ may be negative.
For sufficiently small $\varepsilon$, small $t$, large $b$, and
$R_J\le\varepsilon/2$, the sum
\begin{align*}
 D=\sum_{j<J}\big[&w(R_j)(a_j-a_{j+b})\\
                  &+2t B_+(R_j)\big]
\end{align*}
is at most $-d b$ for a constant $d>0$. Indeed the required bounds
on $a_j$ are $\beta-\varepsilon'$ and $\beta+4R_j/3+\varepsilon'$ with
small tolerance, and the strict upper bound with saving $\delta$
when $11/20\le R_j\le19/20$. These follow from the preceding
estimates for this finite grid, taking $b$ large enough for the
offset and then $u$ small and $k$ large.

To see the sign, shift the second sum by $b$ indices.
On the descending part of the weight the coefficients of $a_j$
are positive and see the saving. On the rising part they are negative
and use the lower bound. The constant $\beta$ cancels.
For the linear profile $4R/3$ the contribution divided by $b$ tends
to $(4/3)\int w$ as the mesh and $t$ tend to zero. On the other hand
\[
 2\int_0^{R_0}B(R)\,\frac{dR}{R}
 =-\frac{4}{3}\int_0^{R_0}w(R)\,dR
\]
by reversing integration order. For $R\ge\varepsilon$ monotonicity
gives $R^2\Theta(R)\le w(R)/2$. Thus replacing $B$ by $B_+$
and using the lower profile at the small end cost only $O(\varepsilon)$.
In detail, the coefficient after shifting is
$w(R_j)-w((1+t)R_j)$, with the weight extended by zero.
Dividing by $t$ gives $-R_jw'(R_j)+O(t)$ uniformly.
The logarithmic mesh is $\log(1+t)/b$. Hence the sum of
positive coefficients divided by $b$ tends to the total drop
of the weight, one, on the strict interval. The negative
coefficients have the same total magnitude, all at radii
$O(\varepsilon)$. The linear-profile integral follows by parts.
Also $|B|\le 2R$ near zero, so even stopping the sum below
$\varepsilon/2$ costs only $O(\varepsilon)$ in the normalized
integral. Choose $\varepsilon$ and the profile tolerance small
compared with $\delta$, then $t$ small and $b$ large. This
leaves a strictly negative bound independent of $k$.

\medskip
\noindent\textbf{Transporting the cells.}
For $h<J$ divide the slope interval equally into
$\lfloor H_h^2/(8\lambda^6 u)\rfloor$ cells. At midpoint slope $m$
assign the index
\[
 j=h+\left\lfloor\log_\lambda
 \frac{\sqrt{5/4}}{\sqrt{1+m^2}}\right\rfloor .
\]
Inscribe the area-$u$ wedge of radius $R_{j+2}$ centred on that ray.
Indeed, putting $c=\sqrt{1+m^2}$, we have
$H_h c\le R_j<\lambda H_h c$. The wedge half-slope
$\alpha=u/R_{j+2}^2$ changes $m$ by at most
$c^2\alpha/(1-m\alpha)$, less than the half cell width
(which is at least $\lambda^6u/H_h^2$) for sufficiently
small $u$ at fixed mesh. Its horizontal reach is at most
$H_h(1+m\alpha)/\lambda<H_h$.
The leftover area is at most
$H_h^2(1-\lambda^{-6})/8+u$.

\medskip
\noindent\textbf{Area-preserving motion.}
Choose a smooth bump $\chi\ge0$ with positive integral and support strictly inside the slope interval. Put
\[
 X=\int_{1/4}^{1/2}\frac{m\chi(m)}{1+m^2}\,dm>0.
\]
On the triangle of reach $H=H_h$ set $m=y/x$, $R=Hc$ and
\begin{align*}
 P(m)&=Hc^2\chi(m)\Theta(R),\\
 \Psi(x,y)&=x(1-x/H)P(m)\,\zeta(x/\sigma),
\end{align*}
where $\zeta$ is smooth, zero up to $1/2$ and one from $1$
onwards. Use the time-$t$ flow of
$F=(\partial_y\Psi,-\partial_x\Psi)$. The apex is fixed. Each
side is invariant since $\Psi$ is constant there. The Jacobian
determinant stays one since its logarithmic derivative is
$\operatorname{div}F=0$. For fixed cutoff $\sigma$ and positive
lower bound on $H$, all required derivatives are bounded uniformly.

Let $S$ sum, over the inscribed wedges, the change in expected
optimum when their points move with the triangle. If no fan
satisfies~\eqref{eq:gap}, then
\[
 S\ge-kJ(\eta+2e),
\]
where $ke$ bounds the mean cost of the leftover set per triangle.
Before motion the wedge costs sum to at most the cell costs by
deletion. After motion their sum plus the cost on the moved
leftover dominates the triangle optimum. The joint uniform law
is preserved, and the integral estimate bounds the cost on either
leftover set by $O(k(\lambda-1+u))+o(k)$. For the curved boundary
after motion use the same outer grids, since a smooth image of a
finite union of segments has area zero.

\medskip
\noindent\textbf{Variation of a single plan.}
Use coordinates $(r,s)$ along and across the middle ray.
Writing $\theta=\arctan m$, the radial and transverse velocities
on that ray are $\partial_\theta\Psi/r$ and $-\partial_r\Psi$
in polar coordinates. Outside the cutoff the radial velocity is
\[
 c(1-r/R)P'-m(1-2r/R)P/c=Ur+V.
\]
Differentiating $P$ using $dR/dm=Rm/c^2$ gives
\begin{align*}
 U&=-c^2\chi'(m)\Theta-m\chi(m)R\Theta',\\
 V&=R[-U+m\chi(m)\Theta].
\end{align*}
Let $f(r)$ be the radial velocity including the cutoff.
For an edge of vector $v$ the change in length to first order
is $t\,v\cdot\Delta F/|v|$, where $\Delta$ subtracts initial
from final values. The remainder is $O_\sigma(t^2)|v|$ by the
flow expansion in first derivatives. Zero edges stay zero.
Average each fixed optimal plan with its reflection in the ray,
which has the same sampling law. In the reflected average the
field has even radial and odd transverse components. At $s=0$
its derivative matrix is diagonal with entries $f',-f'$ by
zero divergence. Thus we may use $(f(r),-sf'(r))$ with additional
error $O_\sigma(t\alpha)|v|$ by integrating the derivative
difference along the edge, where $|s|\le\alpha r$.
Only the image of a feasible plan is needed. We never differentiate
the optimum.

For a merged minimizing plan let $L$ be its length, $N$ its
number of nonempty routes and
\[
 A=\sum_{v\ne0}(v_r^2-v_s^2)/|v|.
\]
For the linear part of the field the first variation is $UA$.
Applying the inverse stretch $(r,s)\mapsto(r/(1+t),(1+t)s)$
to that plan costs $L-tA+O(t^2 L)$. Its image is feasible on
the wedge at $j+b$. Since the stretch preserves area,
\[
 t\,\mathbb E A\le ku(a_j-a_{j+b})+O(t^2\mathbb E L).
\]
We use this inequality only after summing the coefficients at
a radius, when their limiting sum is nonnegative.

\medskip
\noindent\textbf{The two ends of each route.}
Put $D_0=f-Ur$ and $a=2\sigma$. Then $D_0(0)=0$,
$D_0=V$ for $r\ge a$ and $|D_0'|\le C/a$ by the cutoff formula.
Here and below constants with subscript $\sigma$ may depend on
the fixed lower scale as well. We claim that the remaining
variation equals $2VN$ up to an absolute error bounded by
\[
 C\left(L_Z/a+N_Z\right)+O_\sigma(\alpha)(L+N),
\]
where $Z$ consists of visits with $r\le 2a$, $L_Z$ is their
separate optimum and $N_Z$ counts routes entirely in $Z$.

To see this, approximate the variation on an outward path by
the telescoping increments $\Delta D_0$. On an edge the error
is bounded by
\[
 (C/a)(|v|-v_r)+O_\sigma(\alpha)|v|.
\]
Indeed the horizontal term differs by
$(v_r/|v|-1)\Delta D_0$. In the transverse term use
$|\Delta(sD_0')|\le(C/a)|v_s|+O_\sigma(\alpha)|v|$
and $v_s^2/|v|\le 2(|v|-v_r)$. Reverse the path for an inward
leg. Stop at the first visit beyond $2a$ from each end. The
telescoped values are both $V$, and radial excess over the
direct shortcut differs from length excess by at most
$O(\alpha)$ per end. Between consecutive far visits the residual
field is the constant $(V,0)$ at every vertex, so its increments
vanish, unless the path dips below $a$.
Such a dip adds at least $2a$ to axial travel over the axial
shortcut, hence at least $a$ to length over the straight shortcut
for small $\alpha$. Split there at the lowest visit, measuring
each half outwards. The two telescoped terms are bounded by
$2a\sup|D_0'|$, absorbed by that excess, and the two radial
excesses sum to at most the length excess plus $O(\alpha)$,
also absorbed. For a route entirely in $Z$ charge its full
length and the missing two end terms. All shortcut savings
together are at most $L_Z$, since one could restore deleted
points separately. This proves the claim.

The merged loads give $N_Z\le 2|Z|/k+1$ and
$n'/k\le N\le 2n'/k+1$ for $n'$ wedge visits.
Hence $\mathbb E N$ lies between $ku$ and $2ku+1$.
The area of the truncated wedge is $O(ua^2/R_j^2)$, so both
$\mathbb E L_Z$ and $\mathbb E|Z|/k$ are
$O(kua^2/R_j^2)+o(k)$ by the cell estimate at fixed mesh.

\medskip
\noindent\textbf{Summing at one radius.}
For each $m$, the index formula selects one $h$ at a given $j$
when in range. A negative $h$ would give $R_j>1$, where the
coefficients vanish. For $j<J$ there is no omission at the
small end. At fixed geometric mesh, the slope sums weighted by
$u$ tend as $u$ decreases to integrals with density
$H_h^2/(2\lambda^6)$, by the cell count and interval width.
The floor in the index rule cuts the interval into finitely
many pieces. Replacing $H_h c$ by $R_j$ and the density by
$R_j^2/(2c^2)$ costs $O(\lambda-1)$ by smoothness.
Integration of $U,V$ against this density gives respectively
$Xw(R_j)/2$ and $XB(R_j)/2$, since the integral of $\chi'$ is
zero and $R^3\Theta'=-w$. All wedges at this index can use
the same random plan in ray coordinates for computing expectations.
Thus the first coefficient multiplies the stretch comparison.
The second multiplies the same mean route count, giving the
upper envelope $B_+$ for either sign.

\medskip
\noindent\textbf{Error budget.}
Choose $H_*<\varepsilon/4$ and take $J$ least with $H_J\le H_*$.
Let $I$ be the largest possible integer offset $j-h$ in the
index rule. Since $\log(1+t)\ge t/2$ and
$H_{J-1}>H_*$, we have $tJ\le 2b/H_*$ and $tI\le3b$.
Each radius has total wedge area $O(R_j^2)$ by the same
density calculation. For the $I$ possible tail indices $j\ge J$
this is $O(H_*^2)$. The bounded $U,V$ terms there cost at most
$tk e_1$ per index with $e_1=C H_*^2$, since $|A|\le L$
and the integral bound gives $\mathbb E L=O(ku)$.
The additive one in the route count is absorbed for large $k$.
Summing the preceding bounds yields
\[
 S\le kXD/2+tk\{Je_0+I(e_1+e_0)\}.
\]
Here $e_0$ bounds the remaining error per index in units of $tk$.
The near visits cost $O(a)$ after summation, since the factor
$R_j^{-2}$ cancels against total wedge area. The flow and
stretch remainders cost $O_\sigma(t+\max\alpha)$.
The coefficient errors cost $O(\lambda-1)+o_u(1)$ by
$|A|\le L$ and the count bound. The remaining sampling errors
are $o_k(1)$ for the fixed finite family.

First reduce $H_*$ so $e_1\le Xd/48$. Require
$e_0(2/H_*+3)\le Xd/16$. Choose $\sigma$ small compared with
$H_*$, then $t$ small, $b$ large, $u$ small and finally $k$
large to meet this budget. Since $J=O(b/t)$ at fixed $H_*$
and $\lambda-1=O(t/b)$, increasing $b$ and decreasing $u$
also allow $2Je\le Xdb/16$. Fix $\eta>0$ with
$J\eta\le Xdb/16$. We obtain $S\ge-kXdb/8$ but
$S\le-3kXdb/8$. This proves the finite alternative.
\end{proof}

\section{Moving the depot and the sample}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Fix $p\in Q$. Reflect the two coordinate axes independently so
each points toward the farther side. The horizontal distance $h$
to that side lies in $[1/2,1]$. Every slope from $1/4$ to $1/2$
reaches that side before leaving through the top, up to a possible
corner tie. Thus the triangle based at $p$ of horizontal reach $h$
is precisely the corresponding angular sector in $Q$ up to null
boundaries.

Choose a successful fan for each sufficiently large $k$ from
the finite fan estimate in Section~\ref{sec:fan}, using a fixed ordering. Set $L_k=H/h$.
Scaling its triangle by $h/H$ transports lengths by $h/H$.
In a piece of area $a$ before scaling, the two expected counts are
$k^2a$ and $\lfloor(H/h)^2k^2\rfloor(h/H)^2a$.
Their difference is bounded and their standard deviations are $O(k)$.
Conditionally on each count use the corresponding prefix of a common
uniform sequence in the piece. The expected absolute count
discrepancy is $O(k)$. By~\eqref{eq:growth} and concavity of the
square root its expected routing cost is $O(\sqrt k)$.
Apply this separately to every piece and the union. The mean excess
of serving the parts separately is at least
$(h/H)\eta k-O(\sqrt k)$.

For $|O-p|\le s^2$ retain the same directions based at $O$.
Only points in strips of width $O(s^2)$ about finitely many lines
can change sector membership. Their expected count is $O(s^2k^2)$.
Estimate~\eqref{eq:growth} and the depot estimate therefore change
the mean comparison by $O(sk+1)$, uniformly for the finite list.
Choose $s$ small so that a positive multiple of $k$ remains.

For each region the cost differs from its mean by $o(k)$ in
probability. To see this, minimize over subsets of retained labels,
paying a fixed price $c>0$ per discarded label in addition to the
cost on retained customers in the region. This softened optimum
changes by at most $c$ per coordinate and has variance at most
$n_k c^2$ by the independent-coordinate variance bound. To restore
$r$ omitted points costs at most $K(\sqrt r+r/k+1)$, so the difference
from the true optimum is bounded by the supremum of this expression
minus $cr$, bounded for fixed $c$ and large $k$. Apply Chebyshev's
inequality and then let $c$ decrease to zero. A union bound over the finite list
transfers the positive excess to the sample.

Include the complementary sector as well. Its cost plus that of
the unsplit triangle sector dominates $\mathrm{OPT}$ by
subadditivity. Equation~\eqref{eq:cut} now gives a positive additive
loss of order $k$ with probability tending to one.
Since $L_k\le2$, \eqref{eq:growth} gives $\mathrm{OPT}=O(k)$.
This yields a positive multiplicative loss on a ball about $p$.

Finitely many such open balls cover $Q$. Their union contains a closed
$\rho$-neighbourhood by compactness. Take the smallest loss, the
largest scale-selection threshold and the union of the finite scale
sets. For each depot choose one covering ball before the sample or
the block sequence is given.

The equality of events above gives the bound for every feasible
list on this same sample event.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:failure}]
Use the radius and loss of Theorem~\ref{thm:all}. Take $\varepsilon=\gamma/2$ and any fixed $M$. Since the
finite scales are positive, $n_k$ tends to infinity and eventually
$n_k\ge k$. Select a subsequence with strictly increasing $n_k$.
This extraction is necessary because successive choices from
$\Lambda$ need not give increasing sample sizes. Define a capacity
function equal to $k$ at these sizes and one
elsewhere. The optimum is positive almost surely, so the probability
of success even with exact blocks tends to zero along this
subsequence. The output of Algorithm~1 costs at least $S_M$, so the
conjecture requires $S_M\le(1+\varepsilon)\mathrm{OPT}$ with
probability tending to one. This is a contradiction.
\end{proof}

\section{Scope and verification}
An initial search for earlier work had partial coverage. On 23
and 25 December 2026 we searched OpenAlex, Semantic Scholar, zbMATH,
arXiv and Google Scholar, and on 25 December also CORE and DataCite.
DBLP did not answer.

Besides the conference version, the works we found that cite Nie
and Zhou are two surveys, by Chen~\cite{Chen} and by Zhao et
al.~\cite{Zhao}, Miltenburg's hardness reduction~\cite{Mil} for
capacity three in three dimensions, and the upper bound below two of
Friggstad, Grandoni and Mousavi~\cite{FGM} with free grouping. The last
two do not bound the cost of imposing angular blocks. Chen's preprint
describes the sweep upper bound. The survey of Zhao et
al.~\cite{Zhao} is closed, and we compared it with our result only from
its abstract, indexed fragments of its text, among them its sentence on
Nie and Zhou, which reports the bound $1.55$, and its list of
references, which contains no later work on their algorithm. We have not
read its full text.

Two recent preprints study independent uniform points in a square.
Fan~\cite{Fan} proves a square-root law for routes that pass within
walking distance of every point. Gaudio and Guan~\cite{GG} lower
the upper bound on the constant in the shortest tour law. The theorems of both concern a
single tour without vehicle capacity or depot.

Searches for sweep and angular partition counterexamples revealed no
common positive loss for every $M_k=o(k)$ in this order. These
searches cannot establish priority.

The proof selects quadratic sample sizes and gives no numerical
radius or loss. It says nothing about $M$ proportional to capacity
or $\operatorname{dist}(O,Q)>\rho$.

Lean~4 covers 2 of 2 numbered results here. The comparison
covers 3 of 3 targets, namely the feasible-output theorem, the
corollary and the exact-minimum bound paired with refutation at
the same radius. The library also proves three supporting lemmas, on
sector transfer and signed kernels. The compared theorems do not use
them, and they lie outside the comparison.
The fan estimate is internal and the rank example illustrative.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Angular\allowbreak{}Partition\allowbreak{}Conjecture\allowbreak{}Counterexample} ($951$ public declarations axiom-checked in the sealed snapshot, plus $41$ generated lemmas; $929$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 2/2 exact (automated check only).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($14$ definitions, $2$ theorem signatures), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/uniform-counterexample-nie-zhou-angular-partition}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:all}: Feasible outputs & Lean Kernel & \texttt{Angular\allowbreak{}Partition\allowbreak{}Conjecture\allowbreak{}Counterexample.\allowbreak{}uniform\_\allowbreak{}gap\_\allowbreak{}feasible\_\allowbreak{}outputs} \\
Corollary~\ref{cor:failure}: Failure of the conjecture & Lean Kernel & \texttt{Angular\allowbreak{}Partition\allowbreak{}Conjecture\allowbreak{}Counterexample.\allowbreak{}nie\allowbreak{}Zhou\allowbreak{}Conjecture\_\allowbreak{}fails\_\allowbreak{}near\_\allowbreak{}unit\allowbreak{}Square} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}